\documentclass[11pt]{article}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Exact code return under disjoint interblock anyon interactions},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newcommand{\vac}{\mathbf 1}
\newcommand{\Exit}{\mathsf{Exit}}
\title{Exact code return under disjoint interblock anyon interactions}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We calculate the exact return operator of an open array of four-anyon vacuum-encoded blocks subject only to static vacuum-channel interactions between adjacent blocks. For Ising and Fibonacci anyons the compression is a scalar product of elementary link amplitudes, even for entangled logical inputs. The joint nonvacuum indicators of the intervening prefix charges follow a product Bernoulli law. This yields dimension-independent bounds for leakage, a quadratic short-time susceptibility proportional to the sum of squared signed couplings, and an exact revival criterion. The prefix law does not imply independence of the individual block charges.
\end{abstract}

\section{Problem and contract}
Fusion-channel projectors and non-Abelian encodings are established tools of anyon theory \cite{nayak,golden}. Here we isolate a special static interaction for which the code survival probability can be calculated without a bath approximation or an estimate by the sum of absolute coupling strengths. Our question is whether the different interblock interactions contribute coherently to loss from the joint vacuum encoding, or whether the exact fusion measurements resolve the contributions.

Let $n\geq1$ and consider $4n$ ordered identical anyons of type $a=\sigma$ (Ising) or $a=\tau$ (Fibonacci) in total charge $\vac$. We use the fusion rules
\[
 \sigma\times\sigma=\vac+\psi,\quad \psi\times\sigma=\sigma,\quad
 \psi\times\psi=\vac,\qquad
 \tau\times\tau=\vac+\tau.
\]
Write $a\times a=\vac+b$ with $b=\psi$ or $\tau$, respectively. The vacuum is the tensor unit. Each consecutive four-anyon block encodes a two-dimensional space with block total charge $\vac$. Let $P$ be the orthogonal projector onto the simultaneous vacuum condition of all $n$ blocks in the full total-vacuum Hilbert space $\mathcal H$. Initial states may be any density operator supported on $P$.

For $j=1,\ldots,n-1$, let $\Pi_j$ be the normalized orthogonal projector onto vacuum fusion of the two physical anyons at positions $4j$ and $4j+1$. Fix arbitrary real $J_j$ and the exact Hamiltonian
\[
 H=\sum_{j=1}^{n-1}J_j\Pi_j,\qquad U(t)=e^{-itH},\quad t\in\mathbb R.
\]
The pairs are disjoint; in particular no wrapping or other bond is included. Units are chosen so that $\hbar=1$. The relevant real orthonormal associator conventions in order $(\vac,b)$ are
\[
 F^{\sigma\sigma\sigma}_\sigma=\frac1{\sqrt2}
 \begin{pmatrix}1&1\\1&-1\end{pmatrix},
 \qquad
 F^{\tau\tau\tau}_\tau=
 \begin{pmatrix}\varphi^{-1}&\varphi^{-1/2}\\
 \varphi^{-1/2}&-\varphi^{-1}\end{pmatrix},\quad
 \varphi=\frac{1+\sqrt5}{2}.
\]
Only the squared vacuum entry $p=d_a^{-2}$ matters below: $p=1/2$ or $\varphi^{-2}$, where $d_a$ is the quantum dimension. These matrices are the standard normalized recouplings, not a rescaled Temperley--Lieb generator. Rephasing basis vectors leaves the conclusions unchanged.

\section{Fusion coordinates and exact code projection}
Use the orthonormal left-comb basis of admissible fusion paths $x_0=\vac,x_1,\ldots,x_{4n}=\vac$, where $x_i$ is the total of the first $i$ objects and $x_i\in x_{i-1}\times a$. Write $Q_j$ for the projection onto $x_{4j}=\vac$. Then
\begin{equation}\label{code}
 P=\prod_{j=1}^{n-1}Q_j.
\end{equation}
Indeed a tree can resolve each four-block charge $y_j$ and all the nested prefix totals $x_{4j}$ simultaneously: first resolve the blocks, then successively fuse their outputs. All $y_j=\vac$ implies all prefixes vacuum. Conversely if all prefixes, including the endpoints, are vacuum, fusion of $\vac$ with $y_j$ yields $\vac$ only when $y_j=\vac$. Induction proves the reverse condition in the same compatible tree. This proves equality of the projections themselves, not just agreement of their dimensions.

In the left comb every code path has $x_{2i-1}=a$, every $x_{4j}=\vac$, and each internal even charge $x_{4i-2}\in\{\vac,b\}$ independently. The third charge of a vacuum four-block must be $a$ since only $a$ can fuse with $a$ to vacuum. Thus $\dim P\mathcal H=2^n$. In the full Ising vacuum space, pair charges $\vac,\psi$ have a single even parity condition, giving dimension $2^{2n-1}$. In the Fibonacci space, the transition $(N_\vac,N_\tau)\mapsto(N_\tau,N_\vac+N_\tau)$ gives dimension $F_{4n-1}$, with $F_1=F_2=1$.

For a local pair $(i,i+1)$ in the comb tree, recoupling the adjacent two anyons changes only $x_i$ with $x_{i-1},x_{i+1}$ fixed. For $i=4j$ and exterior labels both $a$, recoupling to the pair's charge and projecting vacuum gives
\begin{equation}\label{local}
 \Pi=F^\dagger
 \begin{pmatrix}1&0\\0&0\end{pmatrix}F
 =\begin{pmatrix}
 p&\sqrt{p(1-p)}\\
 \sqrt{p(1-p)}&1-p
 \end{pmatrix}.
\end{equation}
Allowing all cut labels $x_{4j}$ to take either $\vac$ or $b$ with all odd charges fixed to $a$ yields an invariant subspace $\mathcal V\subseteq\mathcal H$. Every such choice is allowed: $\vac\times a=a$ and $b\times a$ contains $a$ in both theories. The internal even labels are untouched. The dimension of $\mathcal V$ is $2^{2n-1}$; it is all of $\mathcal H$ for Ising, but generally not for Fibonacci. For example for two Fibonacci blocks the accessible dimension is $8$ and the total dimension $13$.

The normalized path basis identifies $\mathcal V$ with a tensor product of binary coordinate spaces, $n$ internal logical labels and $n-1$ cut labels. This is a coordinate isometry on an explicitly invariant subspace, not an assumption of ordinary spatial subsystem factorization for arbitrary anyon states. On $\mathcal V$, $\Pi_j$ acts by \eqref{local} on its own cut only. The $Q_j$ are the corresponding vacuum-coordinate projections. For distinct indices all these operators commute. In particular,
\begin{equation}\label{mom}
 P\Big(\prod_{j\in S}\Pi_j\Big)P=p^{|S|}P
\end{equation}
for any subset $S$ of links: pair each $Q_j$ from \eqref{code} with its own $\Pi_j$, use $Q_j\Pi_jQ_j=pQ_j$, and commute distinct coordinates. Since $P$ has range in the invariant $\mathcal V$, \eqref{mom} holds as an operator on the full $\mathcal H$ after compression.

\section{Return and the joint prefix law}
\begin{theorem}\label{main}
With the contract above, write
\[
 z_j=e^{-itJ_j},\quad A_j=1+p(z_j-1),\quad
 q_j=4p(1-p)\sin^2(tJ_j/2).
\]
Then
\begin{equation}\label{ret}
 P U(t) P=\left(\prod_j A_j\right)P .
\end{equation}
For each subset $D$ of links, introduce the joint prefix effect
\[
 E_D=\prod_{j\in D}(I-Q_j)\prod_{j\notin D}Q_j .
\]
The exact compressed effect is
\begin{equation}\label{joint}
 P U(t)^\dagger E_D U(t) P
 =\left(\prod_{j\in D}q_j\prod_{j\notin D}(1-q_j)\right)P.
\end{equation}
In particular for every normalized initial code density operator the return probability is $\prod_j(1-q_j)$, and the exit probability is $1-\prod_j(1-q_j)$.
\end{theorem}
\begin{proof}
On $\mathcal V$, the commuting local projections have $U(t)=\prod_j U_j$ with $U_j=I+(z_j-1)\Pi_j$. Expansion into subsets and \eqref{mom} prove \eqref{ret}. In the cut coordinate of a vacuum input, \eqref{local} gives the vector
\[
 U_j|\vac\rangle=A_j|\vac\rangle+
 \sqrt{p(1-p)}(z_j-1)|b\rangle.
\]
The two squared norms are $1-q_j$ and $q_j$. In operator form,
\[
 Q_jU_j^\dagger Q_jU_jQ_j=(1-q_j)Q_j,\qquad
 Q_jU_j^\dagger(I-Q_j)U_jQ_j=q_jQ_j.
\]
These identities and the distinct-index commutation yield \eqref{joint} with \eqref{code}; all factors stay inside $\mathcal V$. Taking the trace against a normalized density supported on $P$ proves the probabilities without any factorization assumption on its logical labels.
\end{proof}

An equivalent picture for a pure code vector is that the logical coordinate vector is unchanged, while each boundary coordinate acquires the stated two amplitudes. This explains why both the return amplitude and the entire joint prefix law are input-independent, including for entangled logical states.

The effect $E_D$ specifies nested prefix totals, not the individual block totals after the evolution. For Ising the latter are products of adjacent prefix charges, with vacuum endpoints. For three blocks, two $\psi$ prefixes give block totals $(\psi,\vac,\psi)$, not independent block flips. In Fibonacci, two consecutive nonvacuum prefixes do not in general determine the individual block charge uniquely, because $\tau\times\tau$ has two channels. Thus the independent Bernoulli law is not a claim about arbitrary local charge readouts or logical recovery away from $P$.

\section{Uniform leakage, susceptibility and revival}
Let $\alpha=4p(1-p)$ and $S(t)=\sum_j\sin^2(tJ_j/2)$. In both theories $0<\alpha\leq1$. The product inequality $1-u\leq e^{-u}$ and the union bound applied to Theorem \ref{main} give
\begin{equation}\label{bound}
 1-e^{-\alpha S(t)}\leq \Exit(t)
 \leq\min\{1,\alpha S(t)\}.
\end{equation}
Concavity on $0\leq S\leq1$ and monotonicity for $S\geq1$ imply
\[
 (1-e^{-\alpha})\min\{1,S(t)\}\leq\Exit(t)
 \leq\min\{1,\alpha S(t)\}.
\]
This is a dimension-independent sharp-order bound at all times with arbitrary signs and magnitudes of couplings. At fixed finite $n,J$,
\[
 \Exit(t)=p(1-p)t^2\sum_jJ_j^2+O(t^4).
\]
The Taylor remainder is not uniform for unbounded sizes and coupling magnitudes; the sine bound is the uniform statement.

An exact operator reason for the sum of squares follows from \eqref{mom}:
\[
 PHP=p\sum_jJ_jP,\qquad
 PH^2P=\left(p\sum_jJ_j^2+2p^2\sum_{j<k}J_jJ_k\right)P .
\]
Consequently
\[
 PH(I-P)HP=p(1-p)\sum_jJ_j^2P.
\]
Thus the first-order leakage amplitudes are resolved in orthogonal single-excited prefix sectors. In particular a proposed universal susceptibility lower bound proportional to $(\sum_j|J_j|)^2$ would be false for this frozen family as the number of equal nonzero couplings grows.

The total return equals one iff every $q_j=0$, since each factor is between zero and one. This means $tJ_j\in2\pi\mathbb Z$ for every link. All local unitaries are then identity, and the actual evolution on the code is identity, not merely a revival up to an unknown logical unitary. Zero couplings impose no condition; a positive common revival exists for nonzero couplings precisely when they are commensurate. For Ising a factor is $\cos^2(tJ_j/2)$, and may be zero. For Fibonacci $\alpha<1$, each individual factor is positive, though the product may become small over many links. For $n=1$ the empty product is one.

\section{Checks and scope}
The accompanying exact checks enumerate complete total-vacuum fusion bases, not just the invariant subspace. One uses the normalized projectors and algebraic amplitudes for $n=2,3$, with dimensions $8,32$ (Ising) and $13,89$ (Fibonacci); the second uses distinct weighted coordinates for $n=4$, dimensions $128,610$. They check projection idempotence, metric adjoint, commutators, all code columns, joint probabilities, and signed-coupling susceptibility, including a correlated logical input. These finite diagnostics supplement, rather than establish, the arbitrary-size proof above.

The established projector formulation of interacting anyons includes overlapping bonds in the golden chain \cite{golden}. Here all selected bonds are separated and only the resulting restricted code compression is calculated. The standard encodings and leakage of topological gates have also been examined in \cite{fan,ainsworth,xu}. We claim neither a new anyon recoupling identity nor general braid compilation or solution of an interacting chain. The result is restricted to the stipulated open array, initial vacuum-block encoding and static disjoint vacuum-channel interactions. It does not imply thermal robustness, fault-tolerance thresholds, bath suppression, locality of counterdiabatic controls, or recovery under overlapping interactions.

A companion finite-braid calculation \cite{taoprobe} distinguishes nonvacuum probe charge from target-code charge leakage; here the observables are the distinct nested prefix charges under the specified static disjoint interactions.

{\small\noindent\textbf{Use of AI and contact.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.\par}

\end{document}